\documentclass[10pt]{article}
\usepackage[a4paper,left=24mm,right=24mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{needspace}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{
  bookmarksnumbered=true,
  pdfauthor={Yangcheng Li and Pingzhi Yuan},
  pdftitle={Minimum-Dimension Linear Codes with Exact Regular Elementary Abelian Automorphism Groups},
  pdfsubject={Exact regular permutation automorphism groups and rigid-set spectra}
}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}

\newtheorem*{mainA}{Theorem A}
\newtheorem*{mainB}{Theorem B}
\newtheorem*{mainC}{Theorem C}
\newtheorem*{mainD}{Theorem D}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Aut}{\operatorname{PAut}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\Stab}{\operatorname{Stab}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\wt}{\operatorname{wt}}

\begin{document}

\title{Minimum-Dimension Linear Codes with Exact Regular Elementary Abelian Automorphism Groups}
\author{Yangcheng Li\thanks{Corresponding author. Email: \texttt{liyc@m.scnu.edu.cn}.}\quad
Pingzhi Yuan\thanks{Email: \texttt{yuanpz@scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle

\begin{abstract}
Let $p$ be prime, let $A=C_p^m$ act regularly on $p^m$ coordinates, and let
$\kappa_{p,q}(m)$ be the minimum dimension of an $\F_q$-linear code
with full coordinate-permutation group $A$. For $q\equiv1\pmod p$, we classify exact realizations up to permutation
equivalence in a specified range by orbits of rigid vector sets. For fixed $p$ and
all sufficiently large $m$, we prove $\kappa_{p,q}(m)=a_p(m)$,
where $a_p(d)$ is the least cardinality of a subset of $\F_p^d$
with trivial linear setwise stabilizer. The rigid-set cardinalities
form the entire interval $[a_p(d),p^d-a_p(d)]\cap\mathbb Z$ for all
sufficiently large $d$. This gives an exact two-value formula for
$\kappa_{p,q}(m)$ and a recursion for $a_p(m)$ at logarithmically smaller
rank. For $p=2$, the interval property holds in every rank with a
nonempty spectrum; we determine $a_2(m)$ and $\kappa_{2,q}(m)$ for every
$m\ge2$ and every odd prime power $q$, with explicit initial values.
In all sufficiently large prime-power blocks, exceptional ranks form terminal intervals and
have counting function $(\log_p M)^2+(\log_p M)\log_p\log_p M+O_p(\log M)$.
For $p=2$ we obtain an exact self-similar counting identity.
The proofs combine Fourier rigidity, duality, asymmetric graphs,
probability estimates and reproducible finite certificates.
\end{abstract}

\noindent\textbf{Keywords:} automorphism group of a linear code; regular elementary
abelian group; Fourier character code; rigid subset; minimum dimension;
rigid linear code; extremal dimension; fixed-cardinality counting.

\noindent\textbf{2020 Mathematics Subject Classification:}
Primary 94B05; Secondary 20B25, 05B35.

\section{Introduction}\label{sec:intro}
\paragraph{The inverse problem for permutation groups.}
The study of linear codes and permutation groups has two complementary
aspects: determining the full automorphism group of a given code, and
constructing codes with a prescribed group. The latter belongs to the
framework of Knapp and Schmid \cite{KnappSchmid1980}. Invariance under a
group $G$ alone does not imply that the full permutation group is $G$.
For instance, a group-algebra construction can produce an invariant code
without excluding further coordinate permutations. Determining the full
permutation group of structured code families has a substantial history;
Berger and Charpin \cite{BergerCharpin1996}, for example, study affine-invariant
extended cyclic codes in characteristic $p$ and determine their permutation
groups within affine groups. Here we consider the inverse, extremal question
for the regular translation action in cross characteristic: how small can
the dimension be if every additional coordinate permutation is forbidden?

Throughout this paper, $p$ is a prime, $m\ge2$, and the additive group
$A=\F_p^m$ acts by translations on coordinates indexed by $A$ itself.
For a prime power $q$ define
\begin{equation}\label{eq:kappa}
\kappa_{p,q}(m):=\min\{\dim_{\F_q}C:
 C\leq\F_q^A,\ \Aut(C)=A\},
\end{equation}
where the minimum is $+\infty$ when no such code exists. The group
$\Aut(C)$ is the pure coordinate-permutation group, not the monomial
or semilinear group. We distinguish the abstract group $C_p^m$ from its
specified regular embedding in the symmetric group whenever necessary.
We work primarily with splitting alphabets $q\equiv1\pmod p$ and also
explain the obstruction in nonsplitting cross characteristic. The modular
case $\operatorname{char}\F_q=p$ is not covered by our main results.

\paragraph{The combinatorial extremal problem.}
A second line of research concerns subsets with no nonidentity symmetry.
Hoffman and Welch \cite{HoffmanWelch1968} introduced \emph{totally variant
sets}, answering a question of Morris Marx, and classified their existence
over prime fields. For dimension at
least two the only exceptions are $(p,d)=(2,2),(2,3),(2,4),(3,2)$.
Their convention omits the zero vector, which does not affect the existence
or the minimum size of a rigid set. Regular sets in geometric group actions
were further studied by Key and Siemons \cite{KeySiemons1987}; graph-based
constructions of representable matroids with prescribed groups also appear
in Babai \cite{Babai1978}.

For $d\ge2$ we call $Z\subseteq\F_p^d$ \emph{rigid} if its setwise
stabilizer in $\GL(d,p)$ is trivial. These are ordinary vector subsets,
not sets of projective points. Define the rigidity spectrum and its minimum by
\begin{equation}\label{eq:ap-intro}
 \mathcal R_p(d)=\{|Z|:Z\subseteq\F_p^d,\ \Stab_{\GL(d,p)}(Z)=1\},
 \qquad a_p(d)=\min\mathcal R_p(d),
\end{equation}
with $a_p(d)=+\infty$ if the spectrum is empty. A rigid set spans
$\F_p^d$, since a proper nonzero subspace is fixed pointwise by a
nonidentity transvection and the zero subspace is fixed by all of
$\GL(d,p)$. All logarithms without a subscript are natural.

Rigid sets are closely related to linear codes with trivial permutation
group: a full-row-rank matrix with distinct columns has a rigid column set
if and only if its row code has trivial permutation automorphism group.
Lefmann, Phelps and R\"odl \cite{LefmannPhelpsRodl1993} proved that a
random binary $[k,d]$ code is rigid with probability tending to one when
$\min(d,k-d)\ge(2+\varepsilon)\log_2 k$ for fixed $\varepsilon>0$.
For fixed general alphabets, Li, Wang and Zhou \cite{LiWangZhou2026}
obtain a corresponding high-probability result for monomial automorphisms
modulo the unavoidable scalar matrices. Haily and Harzalla
\cite{HailyHarzalla2015} study smallest codes with trivial group and
construct binary $[2d,d,3]_2$ codes for $d\ge6$; an asymmetric optimal
binary code also occurs in \cite{Kurz2021}. For a fixed rank $d$, we ask which lengths $k$ admit a code with
trivial permutation group. Equivalently, we seek the entire spectrum
$\mathcal R_p(d)$. Near its lower endpoint the redundancy $k-d$ can be
as small as $\lceil\log_p k\rceil$. The high-probability results above
leave open the existence question at these prescribed lengths. Our
finite certificates make the initial values used in the binary recursion
independently checkable.

\paragraph{Why Fourier rigidity and duality are needed.}
When $q\equiv1\pmod p$, translation-invariant codes split into character
lines, and a code of dimension $k$ is specified by $k$ Fourier indices in
$\F_p^m$. Triviality of the linear stabilizer of these indices rules out
extra affine automorphisms, but does not by itself rule out nonaffine
permutations. Our short-independence theorem resolves this difficulty by
identifying all $p$th-root-valued words in the code as scalar characters.
The short-dependence condition is related to the Sidon-set viewpoint in
\cite{CzerwinskiPott2024}. A dual generator matrix then changes the
ambient rank from $m$ to $k-m$. Distinct dual columns force
$k\le p^{k-m}$, suggesting the lower candidate $m+\lceil\log_p m\rceil$.
Near that candidate, the auxiliary vector space has only $O_p(m)$ points,
whereas the original code has $p^m$ coordinates. Determining which small
cardinalities occur in the auxiliary rigidity spectrum is consequently
central to the exact extremal problem.

\paragraph{Main results.}
We first establish the structure of the rigidity spectrum, including a
recursion for its lower endpoint.
\begin{mainA}
For every fixed prime $p$ and all sufficiently large integers $d$, let
$h=\lceil\log_p d\rceil$. Then
\begin{align}
 \mathcal R_p(d)&=\{a_p(d),a_p(d)+1,\ldots,p^d-a_p(d)\},\label{eq:gap-intro}\\
 a_p(d)&=d+h+\mathbf1_{\{p^h-d-h<a_p(h)\}}.\label{eq:rec-intro}
\end{align}
Here $\mathbf1_{\{\cdot\}}$ denotes the indicator of the stated condition.
Explicit sufficient conditions for the interval property are given in
Section~\ref{sec:interval}. The binary case is completely determined in
Theorem~C below.
\end{mainA}

The next theorem connects this combinatorial result with exact regular
realization. It also describes all equivalence classes in a finite range.

\begin{mainB}
Let $p$ be prime, $m\ge2$, and $r=\lceil\log_p m\rceil$.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item Let $q\equiv1\pmod p$, $s\ge2$, and $k=m+s$. If
$k-p^{s-1}\ge p+3$, there exists a $[p^m,k]_q$ code with full group $A$
if and only if $p^s-k\in\mathcal R_p(s)$. Moreover, the permutation
equivalence classes of all such codes correspond bijectively to the
$\GL(s,p)$-orbits of rigid subsets of $\F_p^s$ of size $p^s-k$.
In particular, if $r\ge p+2$, then
\[
 \kappa_{p,q}(m)=m+r\quad\Longleftrightarrow\quad
 p^r-m-r\in\mathcal R_p(r).
\]
\item For fixed $p$ and all sufficiently large $m$, uniformly in
$q\equiv1\pmod p$,
\begin{equation}\label{eq:main-intro}
 \kappa_{p,q}(m)=a_p(m)=
 \begin{cases}
 m+r,&m\le p^r-r-a_p(r),\\
 m+r+1,&m>p^r-r-a_p(r).
 \end{cases}
\end{equation}
The minimum is attained by a linear complementary-dual (LCD) code
when $p=2$ and by a Euclidean self-orthogonal code when $p$ is odd.
\item If $\operatorname{char}\F_q\ne p$ and $q\not\equiv1\pmod p$,
then $\kappa_{p,q}(m)=+\infty$ for every $m\ge2$.
\end{enumerate}
\end{mainB}

\Needspace{9\baselineskip}
\begin{mainC}
For $d=2,3,4$ the spectrum $\mathcal R_2(d)$ is empty. For every $d\ge5$,
\[
 \mathcal R_2(d)=[a_2(d),2^d-a_2(d)]\cap\mathbb Z,
\]
with initial values
\[
 \begin{array}{c|rrrrrrrrrrrr}
 d&5&6&7&8&9&10&11&12&13&14&15&16\\ \hline
 a_2(d)&12&12&12&13&14&15&16&17&18&19&20&22
 \end{array}
\]
and, for $d\ge17$ and $h=\lceil\log_2d\rceil$,
\[
 a_2(d)=d+h+\mathbf1_{\{2^h-d-h<a_2(h)\}}.
\]
For every odd prime power $q$ and every $m\ge2$,
$\kappa_{2,q}(m)=a_2(m)$, with value $+\infty$ in ranks $2,3,4$.
\end{mainC}

\begin{mainD}
Fix a prime $p$ and a prime power $q\equiv1\pmod p$. Define
\[
 E_{p,q}(M)=\#\{m\in\mathbb Z:2\le m\le M,\
 \kappa_{p,q}(m)>m+\lceil\log_p m\rceil\}.
\]
For all sufficiently large integers $r$, the exceptional parameters in
$p^{r-1}<m\le p^r$ are the final $r+a_p(r)$ integers of that block.
Moreover, as $M\to\infty$,
\begin{equation}\label{eq:exception-intro}
 E_{p,q}(M)=(\log_p M)^2+(\log_p M)\log_p\log_p M+O_p(\log M),
\end{equation}
uniformly over the splitting fields $\F_q$. For $p=2$, $R\ge16$ and
$H=\lceil\log_2R\rceil$, the exact identity is
\[
 E_{2,q}(2^R)=R(R+1)+HR-2^H+1+E_{2,q}(R)-6.
\]
\end{mainD}

\paragraph{How the dimension drops.}
For large $m$, Theorem~B reduces the decision at dimension $m+r$ to
a set of size $p^r-m-r$ in rank $r=\lceil\log_p m\rceil$.
By Theorem~A, only the lower endpoint $a_p(r)$ can obstruct this size,
since $m+r\ge a_p(r)$. The same test decides whether $a_p(m)=m+r$.
This explains both the equality of the two minima and the appearance
of the smaller rank in the recursion. For example, when $p=2$ and
$r=6$, the threshold is $64-6-12=46$. Increasing $m$ from $46$ to $47$
therefore increases the minimum dimension from $52$ to $54$.
Theorem~C supplies all binary initial values, and Theorem~D counts the
ranks at which the larger candidate occurs.

\paragraph{Organization.}
Section~\ref{sec:fourier} proves Fourier character rigidity and the
nonsplitting obstruction. Section~\ref{sec:dual} develops duality and
the finite coding and orbit correspondence. Sections~\ref{sec:interval}
and~\ref{sec:threshold} establish the general interval and recursion
theorems. Section~\ref{sec:examples} completes the binary classification,
and Section~\ref{sec:exception} counts the exceptional ranks.
Appendix~\ref{app:certificate} explains the finite certificates.

\section{Fourier character codes and exact full-group rigidity}\label{sec:fourier}
Fix a prime power $q\equiv1\pmod p$, choose a primitive
$p$th root of unity $\zeta\in\F_q$, and identify the dual
of $A=\F_p^m$ with $A$ using the dot product. For $s,x\in A$ put
\[
\chi_s(x)=\zeta^{s\cdot x},\qquad
C(S)=\Span_{\F_q}\{\chi_s:s\in S\}\leq\F_q^A.
\]
The characters form a basis of $\F_q^A$. The projection onto
$\F_q\chi_s$ sends $f$ to the function
$x\mapsto p^{-m}\sum_{a\in A}\chi_s(-a)f(x+a)$.
It preserves every translation-invariant code, being a linear combination
of translations. Hence each such code is uniquely $C(S)$ for a subset
$S\subseteq A$, with $\dim C(S)=|S|$. If $S$ generates $A$, then the character generator
matrix has pairwise distinct columns. The translation action of $A$
is automatically contained in $\Aut(C(S))$. Here $C^{\star t}$ denotes
the span of all coordinatewise products of $t$ words of $C$, and all
duals and hulls below use the Euclidean inner product.

\begin{proposition}\label{prop:hull}
For every $S\subseteq A$ and every splitting alphabet,
\[
 C(S)^\perp=C(A\setminus(-S)),\qquad
 \dim\bigl(C(S)\cap C(S)^\perp\bigr)=|S\setminus(-S)|.
\]
Consequently $C(S)$ is LCD if and only if $S=-S$, and is self-orthogonal
if and only if $S\cap(-S)=\varnothing$. In particular, every
translation-invariant code for $p=2$ and odd $q$ is LCD.
\end{proposition}
\begin{proof}
Character orthogonality gives $\langle\chi_s,\chi_t\rangle=p^m$ if
$s+t=0$ and zero otherwise. Since $p^m\ne0$ in $\F_q$, the characters
indexed by $A\setminus(-S)$ form a basis of the dual, and the hull has
basis indexed by $S\cap(A\setminus(-S))$. This proves all assertions.
\end{proof}

\begin{definition}\label{def:short}
A spanning set $S\subseteq\F_p^m$ is \emph{$b$-independent} if every set
of at most $b$ distinct vectors in $S$ is linearly independent over
$\F_p$. Equivalently, for the matrix $B$ with columns $S$, the code
$\ker B$ has no nonzero word of weight at most $b$.
\end{definition}

\begin{lemma}\label{lem:roots}
If $S\subseteq\F_p^m$ is $(p+2)$-independent and
$f\in C(S)$ satisfies $f(x)^p=1$ for all $x\in A$, then
\[
 f=\zeta^j\chi_s\qquad\text{for some }s\in S,\quad j\in\F_p.
\]
\end{lemma}
\begin{proof}
Write $f=\sum_{s\in S}a_s\chi_s$.  Since $f^p=1$, all nonconstant
Fourier coefficients of $f^p$ vanish.  For distinct $s,t\in S$, consider the
character $\chi_{t-s}$ in this expansion.  The multiset consisting of $p-1$
copies of $s$ and one copy of $t$ contributes $p a_s^{p-1}a_t$.

It is the \emph{only} $p$-multiset of support elements with sum $t-s$.
Indeed, the specified multiset has only two distinct elements, whereas
any competing $p$-multiset has at most $p$. Equality of their sums gives
an $\F_p$-linear relation supported on at most $p+2$ distinct elements.
By $(p+2)$-independence, every multiplicity difference is divisible by $p$.  As all multiplicities belong to $\{0,1,\ldots,p\}$ and total $p$,
the only distinct multisets with this property are the two multisets
consisting of $p$ copies of two individual support elements; both have sum
zero.  The special sum $t-s$ is nonzero and its multiset is not a pure
$p$-fold repetition.  Uniqueness follows.

It follows that $p a_s^{p-1}a_t=0$.  Since the characteristic of $\F_q$ is
not $p$, at most one $a_s$ is nonzero.  Thus $f=a_s\chi_s$ and $f^p=1$
forces $a_s^p=1$, as claimed.
\end{proof}

\begin{theorem}\label{thm:primeFourier}
Suppose $S\subseteq\F_p^m$ spans $\F_p^m$ and is $(p+2)$-independent.
Let $L(S)=\{T\in\GL(m,p):T(S)=S\}$. Then
\begin{equation}\label{eq:fullaut}
 \Aut(C(S))\cong A\rtimes L(S),
\end{equation}
where the linear part on coordinate positions is
$\{L^{-\mathsf T}:L\in L(S)\}$, acting contragrediently.
The code is LCD for $p=2$ and Euclidean self-orthogonal for odd $p$.
In particular, $L(S)=1$ implies $\Aut(C(S))=A$.
\end{theorem}
\begin{proof}
Any coordinate permutation $\sigma$ preserving $C(S)$ sends each $\chi_s$
to a $p$th-root-valued codeword. By Lemma~\ref{lem:roots},
$\chi_s\circ\sigma^{-1}=\zeta^{a_s}\chi_{\pi(s)}$ with $a_s\in\F_p$.
The images of the basis characters are linearly independent, so
$\pi$ is a permutation of $S$.  If $\sum c_s s=0$ in $A$, then
$\prod_s\chi_s^{c_s}=1$ pointwise.  Pulling this identity through $\sigma$
yields both $\sum c_s\pi(s)=0$ and $\sum c_s a_s=0$.
Since $S$ spans, $\pi$ extends to an invertible $\F_p$-linear map
$L:A\to A$ and $s\mapsto a_s$ extends to a linear functional, represented
by some $b\in A$. For every $s\in S$ and $x\in A$ we have
$s\cdot\sigma^{-1}(x)=s\cdot(b+L^{\mathsf T}x)$.
As $S$ spans, $\sigma^{-1}(x)=b+L^{\mathsf T}x$.
Conversely, all translations and all maps $x\mapsto L^{-\mathsf T}x$
with $L\in L(S)$ preserve $C(S)$, proving~\eqref{eq:fullaut}.

The orthogonality assertions follow from Proposition~\ref{prop:hull}:
$-S=S$ when $p=2$, and $(p+2)$-independence excludes $0$ and opposite
pairs when $p$ is odd.
\end{proof}

\begin{proposition}\label{prop:schur}
If $S$ is $2p$-independent and $k=|S|$, then
\begin{align}
 \dim C(S)^{\star t}&=\binom{k+t-1}{t},\qquad 1\le t<p,\label{eq:schurt}\\
 \dim C(S)^{\star p}&=1+\binom{k+p-1}{p}-k.\label{eq:schurp}
\end{align}
\end{proposition}
\begin{proof}
Products of $t$ characters are indexed by sums of $t$ elements of $S$.
For $t\le p$, equality between two such sums gives a relation supported
on at most $2p$ distinct vectors. By independence, all multiplicity
differences are divisible by $p$. For $t<p$, they are zero. For $t=p$,
the only distinct multisets with this property are pure $p$-fold
repetitions, all of which have sum zero. Counting distinct sums and
using linear independence of the characters proves the two formulas.
\end{proof}

\begin{remark}
The $(p+2)$-independence condition is sufficient, not necessary, for
\eqref{eq:fullaut}. For $p=2$ it can be replaced by the Sidon condition
that the unordered sums of distinct elements of $S$ are pairwise
different (the nonconstant coefficients of $f^2$ then suffice).
The stronger $2p$-independence hypothesis above gives both the full
permutation group and the entire displayed Schur-power profile.
\end{remark}

\begin{proposition}\label{prop:nonsplit}
Let $\operatorname{char}\F_q\ne p$ and $m\geq2$. If
$q\not\equiv1\pmod p$, then no $\F_q$-linear code on $A=\F_p^m$
has full coordinate-permutation automorphism group equal to the
regular translation group $A$.
\end{proposition}
\begin{proof}
Let $L/\F_q$ be a splitting extension containing all $p$th roots
of unity. If $C\leq\F_q^A$ is translation-invariant, then
$C\otimes_{\F_q}L$ is the span of a set of character lines
$\{L\chi_s:s\in S\}$. This extension is defined over $\F_q$,
so its support $S$ is invariant under multiplication by $q$ on $A$:
this is precisely the Galois Frobenius action on the character indices.
The coordinate multiplier $x\mapsto q^{-1}x$ (with $q^{-1}$ taken
in $\F_p$) sends $\chi_s$ to $\chi_{qs}$ under the pullback action
$f\mapsto f\circ\sigma^{-1}$, so it preserves $C\otimes_{\F_q}L$.
Faithful scalar extension shows that it preserves $C$.
When $q\not\equiv1\pmod p$ this multiplier is nonidentity, fixes
$0$, and is not a translation. Thus the full permutation group
strictly contains $A$.
\end{proof}

\section{Duality and finite-parameter rigidity}\label{sec:dual}
The essential dimension reduction comes from dual generator matrices.
We record the elementary correspondence explicitly so it can be used
in both directions later.

\begin{lemma}
\label{lem:dualcolumns}
Let $B\in\F_p^{d\times k}$ have rank $d$ and let
$H\in\F_p^{e\times k}$ have rank $e=k-d$ and rowspace $\ker B$. Then
\[
\Aut(\operatorname{rowspan}B)
 =\Aut(\operatorname{rowspan}H).
\]
The columns of $B$ are pairwise distinct and form a rigid set if and
only if the columns of $H$ are pairwise distinct and form a rigid set.
\end{lemma}
\begin{proof}
The rowspaces are orthogonal complements; consequently their
permutation automorphism groups coincide. For a full-row-rank
matrix with distinct columns, a coordinate permutation preserves its
rowspace precisely when it permutes its column set by an invertible
linear transformation; the inducing transformation is unique. A matrix with repeated columns has a nonidentity coordinate
transposition preserving its rowspace. Hence triviality of either
permutation group forces both column lists to be distinct, and for
distinct columns the preceding identification gives exactly the stated
equivalence.
\end{proof}

\begin{proposition}\label{prop:spectrumduality}
Let $d,e\ge2$ and $k=d+e$. Then
\begin{equation}\label{eq:spectrumduality}
 k\in\mathcal R_p(d)\quad\Longleftrightarrow\quad
 k\in\mathcal R_p(e)\quad\Longleftrightarrow\quad
 p^e-k\in\mathcal R_p(e).
\end{equation}
Negative integers are understood not to belong to a rigidity spectrum.
\end{proposition}
\begin{proof}
If a rigid $k$-element set in $\F_p^d$ is listed as the columns of $B$,
then $B$ has rank $d$. A rank-$e$ generator matrix for $\ker B$
has distinct columns forming a rigid set by Lemma~\ref{lem:dualcolumns}.
The reverse implication follows by interchanging $d$ and $e$.
Finally a set and its complement in $\F_p^e$ have the same stabilizer.
\end{proof}

In fact the correspondence in Proposition~\ref{prop:spectrumduality}
is a bijection on linear-equivalence classes. Two ordered column matrices
represent linearly equivalent unordered sets precisely when they differ
by an invertible row transformation and a column permutation. Passing to
their orthogonal row codes preserves this relation in both directions;
complementation also commutes with the action of $\GL(e,p)$. We will use
this orbit version of the duality below.

The dimension duality does not require a minimum-distance condition:
a rigid column set may contain the zero vector. Short independence is
needed only for the Fourier realization criterion, not for rigidity of
the auxiliary column sets.

\begin{lemma}
\label{lem:spectrumsym}
For $d\ge2$ and $N=p^d$:
\begin{enumerate}[label=(\roman*),nosep]
\item $t\in\mathcal R_p(d)$ if and only if $N-t\in\mathcal R_p(d)$.
\item Adjoining or deleting the zero vector preserves rigidity.
\item If $\mathcal R_p(d)\ne\varnothing$, then both $a_p(d)$ and
$a_p(d)+1$ belong to $\mathcal R_p(d)$.
\end{enumerate}
\end{lemma}
\begin{proof}
The setwise stabilizers of a subset and its complement coincide.
Every linear map fixes the origin, proving (ii). A minimum rigid set
cannot contain the origin; adjoining it proves (iii).
\end{proof}

\begin{lemma}\label{lem:randomsubsetbound}
Fix a prime $p$, an integer $d\ge2$, and put $N=p^d$.
If $X$ is a uniformly chosen $t$-element subset of $\F_p^d$, where
$1\le t\le N-1$, then
\begin{equation}\label{eq:subsetorbitbound}
 \Pr\bigl(\Stab_{\GL(d,p)}(X)\ne1\bigr)
 \le (N+1)p^{d^2}
 \exp\!\left(-(1-p^{-1})t\left(1-\frac{t}{N}\right)\right).
\end{equation}
\end{lemma}
\begin{proof}
Every nonidentity $L\in\GL(d,p)$ fixes at most $p^{d-1}$ vectors,
so at least $(1-p^{-1})N$ vectors belong to cycles of length at least two.
Choose a Bernoulli subset $Y$ with inclusion probability $\alpha=t/N$.
For a cycle of length $\ell\ge2$, the probability of being either
completely included or completely excluded is
$\alpha^\ell+(1-\alpha)^\ell$.  By monotonicity of the $\ell^s$-norm,
\[
 \alpha^\ell+(1-\alpha)^\ell
 \le\bigl(\alpha^2+(1-\alpha)^2\bigr)^{\ell/2}
 \le\exp\bigl(-\ell\alpha(1-\alpha)\bigr).
\]
Multiplying over the cycles gives
\[
 \Pr(LY=Y)\le
 \exp\bigl(-(1-p^{-1})N\alpha(1-\alpha)\bigr).
\]
The binomial distribution $\mathrm{Bin}(N,t/N)$ has $t$ as a mode;
consequently the probability that the Bernoulli subset has cardinality
$t$ is at least $1/(N+1)$.  Conditioning on that cardinality
introduces a factor at most $N+1$.  Finally
$|\GL(d,p)|<p^{d^2}$, and a union bound proves the result.
\end{proof}

\begin{lemma}\label{lem:randomT}
Fix a prime $p$ and put $N=p^r$. For all sufficiently large $r$ and
any integer $k$ satisfying
\begin{equation}\label{eq:randomrange}
 \frac{N}{p^2}\le k\le N-\mathcal A_p r^2,
 \qquad\mathcal A_p=\left\lceil\frac{4p^3\log p}{p-1}\right\rceil+1,
\end{equation}
there exists a rigid $k$-element subset $T\subseteq\F_p^r$ such that
the matrix $H$ with columns $T$ has rank $r$ and its row code has
minimum distance at least $2p+1$.
\end{lemma}
\begin{proof}
Choose $T$ uniformly among the $k$-subsets of $\F_p^r$ and put
$\alpha=k/N$ and $t=N-k$. Lemma~\ref{lem:randomsubsetbound} and
$\alpha\ge p^{-2}$ give
\[
 \Pr\bigl(\Stab_{\GL(r,p)}(T)\ne1\bigr)
 \le(N+1)p^{r^2}\exp\left(-\frac{p-1}{p^3}t\right)=o(1),
\]
where the last estimate follows from $t\ge\mathcal A_p r^2$ and is
uniform over the stated range.

For the distance assertion, fix $u\in\F_p^r\setminus\{0\}$.
The hyperplane $u^\perp$ contains $N/p$ points. If at most $2p$
columns lie outside this hyperplane, at most $2p$ positions can be
deleted so that all remaining columns lie inside it. Sampling a
uniformly random ordering of $T$ without replacement, the probability
that any specified $k-j$ positions lie in $u^\perp$ is at most
$p^{-(k-j)}$. Thus
\[
 \Pr\bigl(\wt(uH)\le2p\bigr)
 \le\sum_{j=0}^{2p}\binom{k}{j}p^{-(k-j)}
 \le(2p+1)k^{2p}p^{2p-k}.
\]
A union bound over the $N-1$ nonzero $u$ gives a failure probability
at most $N(2p+1)k^{2p}p^{2p-k}=o(1)$, uniformly because
$p^{r-2}\le k\le p^r$. Hence a rigid $T$ exists with
$\wt(uH)\ge2p+1$ for every nonzero $u$. This also guarantees full row
rank of $H$ and proves the claim.
\end{proof}

\begin{remark}\label{rem:finiteprob}
The same estimates give a finite sufficient condition: for $N=p^s$
and $2p+1\le k<N$, a rigid $k$-set in $\F_p^s$ whose row code has
minimum distance at least $2p+1$ exists whenever
\begin{equation}\label{eq:finiteprob}
 (N+1)p^{s^2}e^{-(1-p^{-1})k(1-k/N)}
 +N(2p+1)k^{2p}p^{2p-k}<1.
\end{equation}
The terms bound, respectively, the probabilities of failure of rigidity
and of failure of the distance condition.
\end{remark}

\begin{proposition}
\label{prop:universalbound}
Let $p$ be prime, $m\ge2$, and $q\equiv1\pmod p$.
If $C\le\F_q^{\F_p^m}$ has full permutation group equal to the
regular translation group $\F_p^m$, then, writing $k=\dim C$,
\[
 k=m+s,\qquad s\ge1,\qquad m+s\le p^s.
\]
Consequently $k\ge m+\lceil\log_p m\rceil$.
\end{proposition}
\begin{proof}
Every translation-invariant code has a unique Fourier support $S$,
with $|S|=k$. If $S$ does not span $\F_p^m$, two distinct columns of
the Fourier generator matrix coincide; their transposition has fixed
points (as $p^m\ge4$) and hence is an extra nontranslation
automorphism. Thus $S$ spans and $k\ge m$. If $k=m$, then $S$ is a
basis and its coordinate transpositions extend to nontrivial linear
automorphisms stabilizing $S$. Hence $k=m+s$ with $s\ge1$.
Every nonidentity element of $\Stab_{\GL(m,p)}(S)$ induces an extra
affine automorphism of the Fourier code. Thus $S$ is rigid. Apply
Lemma~\ref{lem:dualcolumns} to its rank-$m$ column matrix and a
rank-$s$ matrix for the kernel. The latter has $m+s$ distinct
columns in $\F_p^s$, proving $m+s\le p^s$. Since $m\le p^s$,
we also have $s\ge\lceil\log_p m\rceil$.
\end{proof}

\begin{theorem}\label{thm:allprimes}
Fix a prime $p$.  There exists $m_0(p)$ such that, for every
$m\ge m_0(p)$ and every prime power $q\equiv1\pmod p$,
\begin{equation}\label{eq:asymptoticbound}
 \boxed{
 m+\lceil\log_p m\rceil\ \le\ \kappa_{p,q}(m)\
 \le\ m+\lceil\log_p m\rceil+1.}
\end{equation}
There exists a $q$-ary code of dimension $m+\lceil\log_p m\rceil+1$ with full regular
automorphism group $C_p^m$.  For $p=2$ that code is LCD; for odd $p$
it is self-orthogonal.  It also satisfies the Schur-power formulas
\eqref{eq:schurt}--\eqref{eq:schurp}.
\end{theorem}
\begin{proof}
The lower bound follows from Proposition~\ref{prop:universalbound}.
For the upper bound let $h=\lceil\log_p m\rceil$, $r=h+1$,
$N=p^r$, and $k=m+r$.  Since
$p^{h-1}<m\le p^h$, we have
\[
 k>\frac{N}{p^2},\qquad
 N-k\ge (1-p^{-1})N-r\ge\mathcal A_p r^2
\]
for all sufficiently large $m$. Thus the hypotheses of
Lemma~\ref{lem:randomT} hold.  Choose $T$ as in that lemma,
form $H$ with columns $T$, and choose a full-rank $m\times k$
matrix $B$ with rowspace $\ker H$.

Let $S$ be the columns of $B$.  Then $S$ spans $\F_p^m$ and is
$2p$-independent: a dependency among at most $2p$ columns of $B$
would give a codeword in $\operatorname{rowspan}H$ of weight at most
$2p$.  By Lemma~\ref{lem:dualcolumns}, the rigidity of the distinct
column set $T$ implies that the columns $S$ of $B$ are rigid.
Thus $L(S)=1$.
Theorem~\ref{thm:primeFourier} produces a code $C(S)$ of dimension
$k=m+h+1$, with full group $A$ and the stated properties.
\end{proof}

\begin{corollary}\label{cor:powers}
For every fixed prime $p$, all sufficiently large integers $h$, and
all prime powers $q\equiv1\pmod p$,
\begin{equation}\label{eq:powers}
 \boxed{\kappa_{p,q}(p^h)=p^h+h+1.}
\end{equation}
\end{corollary}
\begin{proof}
If an exact realization has dimension $p^h+s$, then
Proposition~\ref{prop:universalbound} gives $p^h+s\le p^s$.
This excludes $s\le h$. Theorem~\ref{thm:allprimes} supplies
a code with $s=h+1$.
\end{proof}

For later use, put
\[
 \rho_p(d)=\min\{e\ge1:d+e\le p^e\}.
\]
This is the smallest excess over rank permitted by the distinct-column
bound for a dual matrix.

\begin{lemma}\label{lem:twostage}
Let $r\ge2$. If $Z\subseteq\F_p^r$ spans and has trivial setwise stabilizer in
$\GL(r,p)$, then
\[
 |Z|\ge r+\rho_p(r).
\]
\end{lemma}
\begin{proof}
A rigid spanning set has at least $r+1$ vectors: an $r$-element
spanning set would be a basis, and any transposition of its elements
would extend to a nonidentity linear automorphism. Write
$|Z|=r+h$ with $h\ge1$. Let $B$ have the elements of $Z$ as its
columns, and take a rank-$h$ matrix $H$ with rowspace $\ker B$.
By Lemma~\ref{lem:dualcolumns}, its columns are distinct. Therefore
$r+h\le p^h$, and the definition of $\rho_p(r)$ gives the claim.
\end{proof}

\subsection{Finite-parameter coding equivalence}\label{sec:spectrum}

\begin{theorem}\label{thm:finiteorbits}
Let $p$ be prime, $m,s\ge2$, $k=m+s$, and suppose that
\begin{equation}\label{eq:denseaux}
 k-p^{s-1}\ge p+3.
\end{equation}
For every $q\equiv1\pmod p$, the following sets of equivalence classes
are in natural bijection:
\begin{enumerate}[label=(\roman*),nosep]
\item $[p^m,k]_q$ linear codes with full permutation group $A$,
up to coordinate-permutation equivalence;
\item rigid $k$-element subsets of $\F_p^m$, up to $\GL(m,p)$;
\item rigid $(p^s-k)$-element subsets of $\F_p^s$, up to $\GL(s,p)$.
\end{enumerate}
A negative prescribed cardinality gives the empty class set.
Every support in (ii) is $(p+2)$-independent, and every code in (i)
has the orthogonality properties of Theorem~\ref{thm:primeFourier}.
If $k-p^{s-1}\ge2p+1$, the supports are $2p$-independent and
Proposition~\ref{prop:schur} also applies. In particular, exact realization at
dimension $k$ is possible if and only if $p^s-k\in\mathcal R_p(s)$.
If $R_p(s,t)$ denotes the number of rigid $t$-subsets of $\F_p^s$
(with value zero for negative $t$),
then the number of permutation-inequivalent codes in (i) is
\begin{equation}\label{eq:orbitcount}
 \frac{R_p(s,p^s-k)}{|\GL(s,p)|}.
\end{equation}
\end{theorem}
\begin{proof}
By Proposition~\ref{prop:universalbound}, the Fourier support of an exact
realization is rigid and spans $\F_p^m$. Conversely let $S$ be any rigid
$k$-set in that space. List its columns in a matrix $B$ of rank $m$,
and let $H$ be a rank-$s$ generator matrix for $\ker B$.
By Lemma~\ref{lem:dualcolumns} its columns form a rigid $k$-set $T$.
Every hyperplane of $\F_p^s$ contains $p^{s-1}$ points. Since the
columns of $H$ are distinct, for each $u\ne0$ we have
\begin{equation}\label{eq:distance-spectrum}
 \wt(uH)\ge k-p^{s-1}\ge p+3.
\end{equation}
Thus $B$ has no dependence supported on at most $p+2$ columns:
any such dependence would be a nonzero word of its kernel, the row
code of $H$. This makes $S$ $(p+2)$-independent, and
Theorem~\ref{thm:primeFourier} shows that $C(S)$ has full group $A$.

For exact realizations $C(S)$ and $C(S')$, a coordinate permutation
mapping one onto the other conjugates their full automorphism groups
and hence normalizes $A$. Any permutation $\sigma$ normalizing the
translation group satisfies $\sigma(x+a)=\sigma(x)+\varphi(a)$,
where $\varphi$ is an automorphism of the additive group $A$ and
therefore an invertible $\F_p$-linear map. Taking $x=0$ shows that
$\sigma$ is affine. Conversely all affine coordinate maps act on
Fourier supports through their contragredient linear parts; translations
only multiply each character by a nonzero scalar. Consequently $C(S)$
and $C(S')$ are permutation-equivalent precisely when $S$ and $S'$
are linearly equivalent. This proves the bijection (i)--(ii).
Changing the primitive root of unity simply rescales the Fourier indices
by an element of $\F_p^\times$, and does not affect the classes.
The orbit version of Proposition~\ref{prop:spectrumduality} gives
(ii)--(iii): take dual columns $T$ and then the complement
$Z=\F_p^s\setminus T$. The reverse construction lists the complement of
$Z$ in $H$ and takes a generator matrix of $\ker H$.
Finally every rigid $t$-set has an orbit of size $|\GL(s,p)|$,
which proves~\eqref{eq:orbitcount}.
\end{proof}

\begin{corollary}\label{cor:finitebridge}
Let $m\ge2$, $r=\lceil\log_p m\rceil\ge2$ and $q\equiv1\pmod p$.
If $m+r-p^{r-1}\ge p+3$ (in particular, if $r\ge p+2$), then
\[
 \kappa_{p,q}(m)=m+r\quad\Longleftrightarrow\quad
 p^r-m-r\in\mathcal R_p(r).
\]
All optimal codes of the smaller dimension are classified by
Theorem~\ref{thm:finiteorbits}.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{thm:finiteorbits} with $s=r$ and use the universal
lower bound of Proposition~\ref{prop:universalbound}. Since
$m>p^{r-1}$, the distance condition is automatic if $r\ge p+2$.
\end{proof}

\begin{theorem}
\label{thm:rigidspectrum}
Fix a prime $p$. There exists $m_0(p)$ such that for every
$m\ge m_0(p)$ and every prime power $q\equiv1\pmod p$, writing
$r=\lceil\log_p m\rceil$ and $t=p^r-m-r$, one has
\begin{equation}\label{eq:exact-spectrum}
 \boxed{\kappa_{p,q}(m)=
 \begin{cases}
 m+r,&t\in\mathcal R_p(r),\\
 m+r+1,&t\notin\mathcal R_p(r).
 \end{cases}}
\end{equation}
In particular, the minimum dimension is eventually independent of the
splitting alphabet $q$. In either case an optimal code is obtained from
Theorem~\ref{thm:primeFourier}, with the Schur-power properties of
Proposition~\ref{prop:schur}.
\end{theorem}
\begin{proof}
Increase $m_0(p)$ so that $r\ge2p$. Corollary~\ref{cor:finitebridge}
characterizes the smaller candidate dimension $m+r$.
Theorem~\ref{thm:allprimes} guarantees that the minimum
is one of $m+r$ and $m+r+1$. The construction at the larger dimension uses $2p$-independence;
at the smaller dimension $m+r-p^{r-1}\ge r+1\ge2p+1$, so
Theorem~\ref{thm:finiteorbits} gives the same stronger independence.
Proposition~\ref{prop:schur} supplies the Schur-power formulas.
\end{proof}

\begin{corollary}
\label{cor:arigidsharp}
For each fixed prime $p$ and all sufficiently large $r$, put
$h=\lceil\log_p r\rceil$. Then
\begin{equation}\label{eq:arigid-onebit}
 \boxed{a_p(r)\in\{r+h,\ r+h+1\}.}
\end{equation}
If $r+h>p^h$, the exact value is
\begin{equation}\label{eq:arigid-edge}
 \boxed{a_p(r)=r+h+1.}
\end{equation}
In particular, the latter formula holds for every sufficiently large
$h$ and each integer
$\max\{p^{h-1}+1,p^h-h+1\}\le r\le p^h$.
\end{corollary}
\begin{proof}
The elementary dual distinct-column obstruction,
Lemma~\ref{lem:twostage}, gives $a_p(r)\ge r+\rho_p(r)$, where
$\rho_p(r)\ge h$.  Conversely, apply
Theorem~\ref{thm:allprimes} with ambient dimension $m=r$:
its construction produces a spanning support $S\subseteq\F_p^r$
with trivial linear stabilizer and cardinality $r+h+1$.
This proves~\eqref{eq:arigid-onebit}.  If $r+h>p^h$, the
lower bound $a_p(r)\ge r+h+1$ follows because an $h\times(r+h)$
dual matrix cannot have $r+h>p^h$ pairwise distinct columns.
Combine with the upper bound to obtain~\eqref{eq:arigid-edge}.
\end{proof}

\begin{corollary}\label{cor:alphabet}
For each fixed prime $p$ and all sufficiently large $m$, an
$\F_q$-linear code with full regular permutation group $C_p^m$
exists for some dimension, among alphabets satisfying
$\operatorname{char}\F_q\ne p$, if and only if $q\equiv1\pmod p$.
For splitting alphabets its minimum dimension is given by
Theorem~\ref{thm:rigidspectrum}.
\end{corollary}
\begin{proof}
Theorem~\ref{thm:allprimes} gives existence for split alphabets;
Proposition~\ref{prop:nonsplit} excludes every nonsplit alphabet.
\end{proof}

\section{The eventual interval theorem}\label{sec:interval}
The symmetry of the rigidity spectrum does not itself rule out gaps.
The main difficulty is that the direct probability bound is effective only
when the chosen cardinality is sufficiently far from the extremes.
We handle three ranges separately: for $t$ near $r+\lceil\log_p r\rceil$,
apply duality and the probability bound in dimension $t-r$; for intermediate
$t$, use a rigid graphic core and a sparse affine-coset completion;
for large $t$ up to $p^r/2$, use the probability bound in dimension $r$.
Complementation supplies the upper half of the spectrum.
The proof below is quantitative: it gives explicit sufficient conditions
for the three ranges to cover without gaps.

\subsection*{Rigid graphic seeds and coset interpolation}
We construct rigid sets at intermediate cardinalities using asymmetric graphs.
For a full-rank matrix $H$ with distinct columns, the permutation
automorphism group of its row space is the linear setwise stabilizer
of its column set.  We use this observation in both dimensions of a
dual pair.

\begin{lemma}\label{lem:graphicseeds}
For every prime $p$ and every $d\ge12$ the following configurations
exist over $\F_p$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.4em]
\item For each $j\in\{0,1,2\}$ there is a full-row-rank
$d\times(2d+j)$ matrix $M_{d,j}$ whose columns are distinct,
whose row code has trivial coordinate-permutation automorphism group.
\item There is a $2d$-element set $H_d\subseteq\F_p^{d-1}$
spanning $\F_p^{d-1}$, with trivial linear setwise stabilizer,
such that every element of $H_d$ belongs to a dependent
three-element subset of $H_d$.
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{The asymmetric base graph.}
For $v\ge11$, start with the cycle $(0,1,\ldots,v-1,0)$ and add
the chords $\{0,4\}$ and $\{2,7\}$, obtaining $F_v$.
The chord endpoints have successive cyclic gaps $2,2,3,v-7$.
Each original cycle edge is incident with a vertex of degree two,
so the cycle is the unique Hamilton cycle. A graph automorphism
therefore preserves that cycle and its four chord endpoints.
The gap sequence has no nontrivial cyclic or reversal symmetry:
the gaps $3$ and $v-7\ge4$ each occur once and are adjacent, so a
symmetry fixing both gap edges fixes their common endpoint and then
all endpoints. Thus $\operatorname{Aut}(F_v)=1$.
The graph is triangle-free and 2-vertex-connected. It also admits a
proper three-coloring: color vertices $0,\ldots,v-2$ alternately with
colors 1 and 2, color $v-1$ with color 2 if $v$ is even and color 3
otherwise, and recolor vertex 4 with color 3. This respects both chords.

\emph{Three 3-connected cones.}
Form a cone by adjoining an apex $*$ adjacent to every vertex
of $F_d$. For $j=0,1,2$ delete, respectively, two, one, or
zero of the apex edges $\{*,0\}$ and $\{*,2\}$. Call the
result $G_{d,j}$. It has $d+1$ vertices and $2d+j$ edges.
To verify 3-vertex-connectivity, consider deleting at most
two vertices. If the apex is deleted, at most one base vertex
is also deleted, and the surviving original cycle contains a
connected spanning path. If the apex survives, all surviving
vertices except possibly $0$ and $2$ remain adjacent to it.
The vertices $0,2$ are not adjacent to one another, and each
has three neighbors in $F_d$ that \emph{are} adjacent to the
apex. Deleting at most two vertices cannot isolate either
exceptional vertex. Thus every such deletion leaves a
connected graph. The apex has degree at least $d-2>4$,
whereas each other vertex has degree at most four. It is
therefore fixed by every automorphism; restriction to
$F_d$ shows that $\operatorname{Aut}(G_{d,j})=1$.

\emph{Recovering the graph from its cycle matroid.}
We use the following consequence of Whitney's 2-isomorphism theorem
\cite{Whitney1933}, including a direct proof for completeness. Let $G$
be a simple 3-vertex-connected graph with at least four
vertices. A cocircuit of its cycle matroid is a bond
(a minimal nonempty edge cut). The bonds whose deletion
leaves a \emph{connected} cycle matroid are precisely the
vertex stars $\delta(v)$. Indeed, deleting $\delta(v)$ leaves
$G-v$ (and an isolated vertex), and $G-v$ is 2-vertex-connected;
its cycle matroid is connected. If instead a bond $\delta(U)$
has $|U|,|V(G)\setminus U|\ge2$, the bond condition says that
both induced subgraphs are connected and each has an edge.
After deletion their nonempty graphic matroids form a
nontrivial direct sum, so the remaining matroid is disconnected.
Consequently every cycle-matroid automorphism permutes the
intrinsically recognized vertex stars. For distinct vertices
$v,w$, the intersection $\delta(v)\cap\delta(w)$ is the
singleton edge $\{v,w\}$ if they are adjacent and empty
otherwise. The edge permutation is therefore induced by the
permutation of vertices. In particular, a graph with trivial
automorphism group has trivial cycle-matroid automorphism group.

Orient the edges of $G_{d,j}$ arbitrarily, take its vertex-edge
incidence matrix, and delete the apex row. The resulting
matrix $M_{d,j}$ has rank $d$ over every $\F_p$, and its column
matroid is the cycle matroid of $G_{d,j}$. As the graph is simple,
its columns are nonzero and pairwise distinct (indeed, no two
are scalar multiples). A coordinate permutation stabilizing
the row code preserves the represented matroid, hence by the
preceding paragraph is the identity. This proves~(i).

\emph{The rigid $2d$-point core.}
For~(ii), take the \emph{full} cone over $F_{d-1}$. Its
incidence columns after deleting the apex coordinate are
\[
 H_d=\{e_i:0\le i<d-1\}\ \cup\
 \{e_i-e_j:\{i,j\}\in E(F_{d-1}),\ i<j\}
 \subseteq\F_p^{d-1}.
\]
The cycle has $d-1$ edges and there are two chords, so
$|H_d|=(d-1)+(d+1)=2d$. The $e_i$ show that $H_d$
spans, and the simplicity of the graph ensures that no
two distinct columns are proportional. In a represented
graphic matroid, dependent three-element sets are exactly
triangles of the underlying graph. Because $F_{d-1}$ is
triangle-free, these are precisely the $d+1$ apex triangles
$\{e_i,e_j,e_i-e_j\}$, one for each edge $\{i,j\}$ of
$F_{d-1}$. Each basis vector $e_i$ belongs to at least two
such triples (the base graph contains the original cycle),
whereas each difference vector $e_i-e_j$ belongs to exactly
one. Thus a linear transformation preserving $H_d$ must
permute the basis vectors. Its permutation induces a graph
automorphism of $F_{d-1}$ and therefore fixes each $e_i$.
It must be the identity. Every member of $H_d$ appears in
one of these dependent triples, completing~(ii).
\end{proof}

For integers $d\ge16$ and $j\ge0$, put
\begin{equation}\label{eq:cosetgreedy}
 B_p(d,j)=j\bigl(1+2(p-1)d\bigr)
 +(p-2)\binom j2+\mathbf1_{\{p=2\}}\binom j3.
\end{equation}
This polynomial is nondecreasing in both integer arguments.

\begin{lemma}\label{lem:graphicinterpolation}
Let $r\ge2$, $t>r$, $d=\min(r,t-r)\ge16$ and $u=t-2d$.
If $u\in\{0,1,2\}$, or if $u\ge3$ and
\begin{equation}\label{eq:cosetfinite}
 p^{d-1}>B_p(d,u-1),
\end{equation}
then $t\in\mathcal R_p(r)$.
\end{lemma}
\begin{proof}
Put $s=t-r$, so $d=\min(r,s)$ and $u=|r-s|$.

\emph{The three boundary cardinalities.}
If $u\in\{0,1,2\}$, the columns of $M_{d,u}$ from
Lemma~\ref{lem:graphicseeds} form a rigid $t$-set in $\F_p^d$.
If $d=r$ this suffices; otherwise $d=s$ and
Proposition~\ref{prop:spectrumduality} gives $t\in\mathcal R_p(r)$.

\emph{An affine-coset completion when $u\ge3$.}
Embed the set $H_d$ from Lemma~\ref{lem:graphicseeds}
in the hyperplane $W=\F_p^{d-1}$ of $V=W\oplus\F_pe$.
We seek a set
\[
 Y=H_d\cup(e+Z),\qquad Z\subseteq W,\quad |Z|=u.
\]
Put $M=|W|=p^{d-1}$. Under~\eqref{eq:cosetfinite}, the set $Z$
can be selected by the following
\emph{deterministic greedy procedure}. Starting with $Z_0=\varnothing$,
having chosen $j<u$ distinct points $Z_j$, select any point
$x\in W\setminus Z_j$ such that adding $x$ creates none of
these forbidden configurations:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.4em]
\item Two selected points have difference in
$\bigcup_{h\in H_d}\F_p^\times h$.
\item Three distinct selected points are affinely collinear.
\item If $p=2$, four distinct selected points satisfy
$z_1+z_2=z_3+z_4$.
\end{enumerate}
Indeed, after $j$ choices, the number of forbidden candidates for the
next point is at most $B_p(d,j)$ in~\eqref{eq:cosetgreedy}, since
$|H_d|=2d$.
The first term excludes the $j$ existing points and the
at most $(p-1)|H_d|$ forbidden differences from each of them.
For any previously chosen pair, its affine line has at most
$p-2$ further points, giving the second term. In characteristic
two, every previously chosen triple determines at most one
fourth point that creates a repeated unordered pair sum,
giving the last term. Thus the bounds count every possible
new obstruction, including the cases $p=2$ and $p=3$.
By~\eqref{eq:cosetfinite} and monotonicity in $j$, fewer than $M$
points are excluded at every stage. Thus taking the first allowable
point in a fixed ordering of $W$ constructs the required $Z$.

\emph{Recognizing the core by three-element dependencies.}
No pair of distinct elements of $Y$ is linearly dependent:
this holds within $H_d$ by the graphic construction, within
$e+Z$ by comparing the coefficient of $e$, and between the
two parts because their $e$-coordinates differ. Hence a
dependent three-element set has a relation with all three
coefficients nonzero. Such a relation cannot contain exactly
one new point (compare $e$-coordinates). If it contains two
new points $e+z,e+z'$ and one old point $h$, cancellation
of the $e$-coordinate yields $z-z'\in\F_p^\times h$,
contrary to (a). If it contains three new points, their
projections form an affine-collinear triple, contrary to (b).
Therefore no new point belongs to a dependent triple,
whereas every old point does. Thus the union of all dependent
three-element subsets of $Y$ is exactly $H_d$.

\emph{The full linear stabilizer.}
Suppose $L\in\GL(d,p)$ preserves $Y$. The intrinsic
characterization of $H_d$ makes $L$ stabilize $H_d$ and
its span $W$. By Lemma~\ref{lem:graphicseeds}(ii), the
restriction $L|_W$ is the identity. Write
$L(e)=\alpha e+v$ with $\alpha\in\F_p^\times$ and
$v\in W$. Since $e+Z$ is nonempty and is the only part
of $Y$ outside $W$, its affine coset $e+W$ must be
preserved. Hence $\alpha=1$ and $L$ acts on $e+Z$ by
the translation $z\mapsto z+v$. If $p\ge3$ and $v\ne0$,
any translation orbit in $Z$ has $p\ge3$ distinct affinely
collinear points, contrary to (b). If $p=2$ and $v\ne0$,
the set $Z$ is a union of pairs $\{z,z+v\}$. Because
$u\ge3$, at least two distinct pairs occur, both having
pair sum $v$, contrary to (c). Therefore $v=0$ and
$L=I$. Since $H_d$ spans $W$ and $u\ge1$, $Y$ spans
$V$ and is a rigid $t$-element set in $\F_p^d$.

If $d=r$ the desired set has been constructed. If $d=s<r$,
Proposition~\ref{prop:spectrumduality} again transfers the existence
of the rigid $t$-set from rank $d$ to rank $r$.
\end{proof}

\begin{theorem}\label{thm:gapfree}
Fix a prime $p$. For all sufficiently large $r$,
\begin{equation}\label{eq:gapfree}
 \mathcal R_p(r)=\{a_p(r),a_p(r)+1,\ldots,p^r-a_p(r)\},
 \qquad a_p(r)\in\{r+h,r+h+1\},\quad h=\lceil\log_p r\rceil.
\end{equation}
More explicitly, set $c=1-p^{-1}$ and
$K_p=\lceil 8\log p/c\rceil$. It is sufficient that there exist an integer
$b$ satisfying $\max(16,h+1)\le b<r$ and the three inequalities
\begin{align}
 (b^2+b+1)\log p&<c\bigl(r-(r+b)/p\bigr),\label{eq:effective1}\\
 p^b&>B_p(r,r),\label{eq:effective2}\\
 p^{r-1}&>B_p(r,K_pr^2).\label{eq:effective3}
\end{align}
\end{theorem}
\begin{proof}
Write $N=p^r$ and $h=\lceil\log_p r\rceil$.
The lower bound $a_p(r)\ge r+h$ follows from
Lemma~\ref{lem:twostage}. By complement symmetry and the possibility
of adjoining the origin to a minimum rigid set
(Lemma~\ref{lem:spectrumsym}), it is enough to prove that
\begin{equation}\label{eq:middleinterval}
 [r+h+1,N/2]\cap\mathbb Z\ \subseteq\ \mathcal R_p(r).
\end{equation}
In particular, $r+h+1$ belongs to the spectrum, giving the one-bit bound.
The assumed $r>b\ge16$ ensures $r+h+1\le N/2$.

\emph{Range I: $r+h+1\le t\le r+b$.}
Set $s=t-r$ and $N'=p^s\ge p^{h+1}\ge pr$.
Hence $h+1\le s\le b$, and $t/N'\le(r+b)/(pr)$.
The right side of~\eqref{eq:effective1} is positive, so $t<N'$.
Lemma~\ref{lem:randomsubsetbound} bounds the probability of nonrigidity
of a uniformly random $t$-subset of $\F_p^s$ by
\[
 \exp\bigl((b^2+b+1)\log p-c(r-(r+b)/p)\bigr)<1,
\]
where $t\ge r$ was used. Thus $t\in\mathcal R_p(s)$, and
Proposition~\ref{prop:spectrumduality} gives $t\in\mathcal R_p(r)$.

\emph{Range II: $r+b<t<K_pr^2$.}
Write $s=t-r$, $d=\min(r,s)$ and $u=t-2d$.
Here $d\ge16$. If $u\le2$, Lemma~\ref{lem:graphicinterpolation}
applies directly. If $s<r$ and $u\ge3$, then $d=s>b$, $u=r-s<r$
and~\eqref{eq:effective2} gives
$p^{d-1}\ge p^b>B_p(r,r)\ge B_p(d,u-1)$.
If $s\ge r$ and $u\ge3$, then $d=r$, $u=t-2r<K_pr^2$, so
\eqref{eq:effective3} gives the same sufficient inequality.
Lemma~\ref{lem:graphicinterpolation} now gives $t\in\mathcal R_p(r)$.

\emph{Range III: $K_pr^2\le t\le N/2$.}
Lemma~\ref{lem:randomsubsetbound} bounds the failure probability by
\[
 \exp\bigl((r^2+r+1)\log p-cK_pr^2/2\bigr)<1,
\]
since $cK_p/2\ge4\log p$. This completes~\eqref{eq:middleinterval}.
If $a_p(r)=r+h$, its successor is already in~\eqref{eq:middleinterval};
if $a_p(r)=r+h+1$, the interval starts at the minimum. Complementation
supplies the remainder, and no cardinalities beyond the claimed endpoints
can occur.

Finally, for fixed $p$ one can take
$b=\max(16,\lceil\log_p(B_p(r,r)+1)\rceil,h+1)$, which is
$O_p(\log r)$ and satisfies~\eqref{eq:effective2}. For all sufficiently
large $r$ we have $b<r$ and~\eqref{eq:effective1}, because its left side
is $O_p((\log r)^2)$ and its right side is asymptotic to $c^2r$.
Inequality~\eqref{eq:effective3} holds eventually because its right side
is $O_p(r^6)$ while its left side grows exponentially. This proves the
eventual assertion as well as the explicit criterion.
\end{proof}

\section{Recursive rigidity and exact minimum-dimension thresholds}\label{sec:threshold}
Because the full rigidity spectrum is eventually an interval, its
coding-theoretic membership criterion becomes a numerical threshold.
The same duality produces a self-similar recursion in the ambient rank.

\begin{theorem}
\label{thm:rigidrecursion}
Fix $p$.  For all sufficiently large $r$, put
\[
 h=\lceil\log_p r\rceil,\qquad u=p^h-r-h.
\]
Then
\begin{equation}\label{eq:rigidrecursion}
 \boxed{a_p(r)=r+h+\mathbf1_{\{u<a_p(h)\}}.}
\end{equation}
Thus, up to finitely many initial values of $a_p$, the entire
asymptotic rigidity-number sequence is determined recursively by
iterated base-$p$ logarithms.
\end{theorem}
\begin{proof}
By Corollary~\ref{cor:arigidsharp}, the two possible values are
$r+h$ and $r+h+1$. Proposition~\ref{prop:spectrumduality} gives, for
$h\ge2$, the exact equivalence
\[
 r+h\in\mathcal R_p(r)\quad\Longleftrightarrow\quad
 u=p^h-r-h\in\mathcal R_p(h).
\]
Thus the smaller value occurs precisely when $u\in\mathcal R_p(h)$.

For sufficiently large $r$, the smaller rank $h$ is itself in
the range of Theorem~\ref{thm:gapfree}.
The one-bit bound at rank $h$ gives
$a_p(h)\le h+\lceil\log_p h\rceil+1$.
Since $r>p^{h-1}$, it follows that $r+h\ge a_p(h)$
for all sufficiently large $h$.  Consequently
$u=p^h-r-h\le p^h-a_p(h)$.
The interval theorem at rank $h$ now yields the exact logical
equivalence
\[
 u\in\mathcal R_p(h)
 \quad\Longleftrightarrow\quad
 a_p(h)\le u\le p^h-a_p(h)
 \quad\Longleftrightarrow\quad u\ge a_p(h).
\]
The last step remains valid when $u<0$, since then both the
spectrum-membership assertion and the last inequality are false.
Substituting this equivalence proves~\eqref{eq:rigidrecursion}.
\end{proof}

\begin{theorem}
\label{thm:finalthreshold}
Fix $p$.  For all sufficiently large $m$, let
$r=\lceil\log_p m\rceil$ and $h=\lceil\log_p r\rceil$.
Then for every $q\equiv1\pmod p$,
\begin{equation}\label{eq:finalthreshold}
 \boxed{\kappa_{p,q}(m)=a_p(m)=
 \begin{cases}
 m+r,&m\le p^r-r-a_p(r),\\
 m+r+1,&m>p^r-r-a_p(r).
 \end{cases}}
\end{equation}
In particular, writing
$\delta_p(r)=a_p(r)-r-h\in\{0,1\}$, within each
sufficiently large prime-power block $p^{r-1}<m\le p^r$,
the smaller dimension occurs exactly through the integer threshold
\begin{equation}\label{eq:finalthreshold2}
 m\le p^r-2r-h-\delta_p(r),\qquad
 \delta_p(r)=\mathbf1_{\{p^h-r-h<a_p(h)\}}.
\end{equation}
The next integer, and every later one in that block, requires the
larger dimension.
\end{theorem}
\begin{proof}
Theorem~\ref{thm:rigidspectrum} and the interval
identity~\eqref{eq:gapfree} give $\kappa_{p,q}(m)=m+r$ precisely
when $t=p^r-m-r\ge a_p(r)$.  To verify that the upper endpoint
of the spectrum imposes no further restriction, note that
$\,t=p^r-(m+r)\le p^r-a_p(r)$ follows from
$m+r\ge a_p(r)$; this holds for all sufficiently large $m$
since $a_p(r)=r+O_p(\log r)$ and $m\to\infty$.
Thus even for $t<0$ the threshold statement has the correct
interpretation: the lower candidate dimension is impossible.
Theorem~\ref{thm:rigidrecursion}, applied with ambient dimension
$m$, gives the \emph{same} threshold for $a_p(m)$: indeed
$a_p(m)=m+r$ if and only if
$p^r-m-r\ge a_p(r)$.  The other possible value in both cases
is $m+r+1$.  This proves~\eqref{eq:finalthreshold}.
Finally substitute $a_p(r)=r+h+\delta_p(r)$ and use
Theorem~\ref{thm:rigidrecursion} once more to obtain
\eqref{eq:finalthreshold2}.
\end{proof}

\begin{remark}
The recursion can also be applied at finite ranks without an asymptotic
assumption: whenever $h=\lceil\log_p r\rceil\ge2$ and
$a_p(r)\in\{r+h,r+h+1\}$, duality gives
\[
 a_p(r)=r+h+\mathbf1_{\{p^h-r-h\notin\mathcal R_p(h)\}}.
\]
If the interval identity is known at $h$ and $r+h\ge a_p(h)$,
this is exactly~\eqref{eq:rigidrecursion}. The explicit criterion of
Theorem~\ref{thm:gapfree} guarantees the one-bit bound at $r$ when
its inequalities hold. In the general-prime case the finite initial
spectra still need to be supplied for numerical evaluation of the
recursion. Section~\ref{sec:examples} completely determines the
binary spectra and all binary cross-characteristic minimum dimensions.
\end{remark}

\section{Complete binary classification}\label{sec:examples}
Here ``binary'' refers to the translation group and auxiliary vector
spaces; the Fourier alphabet may be any finite field of odd order.
We first determine the full rigidity spectrum, then the minimum dimension
for every rank, using an additional projection-matrix criterion in small ranks.

\begin{proposition}\label{prop:binaryspectra}
The binary rigidity spectra in ranks $5$ through $11$ are
\[
\begin{array}{c|r|c}
 d & a_2(d)&\mathcal R_2(d)\\ \hline
 5&12&\{12,\ldots,20\}\\
 6&12&\{12,\ldots,52\}\\
 7&12&\{12,\ldots,116\}\\
 8&13&\{13,\ldots,243\}\\
 9&14&\{14,\ldots,498\}\\
 10&15&\{15,\ldots,1009\}\\
 11&16&\{16,\ldots,2032\}
\end{array}
\]
The finite claims use the deterministic certificate in
Appendix~\ref{app:certificate}.
\end{proposition}
\begin{proof}
For $d=5$, the bound of Lemma~\ref{lem:twostage} and duality with
ranks $2,3,4$ exclude sizes below $10$ (the spectra in those ranks are
empty by \cite{HoffmanWelch1968}). A rigid set of size $10$ or $11$
without the origin can be normalized by a linear map to contain the
five standard basis vectors, leaving $\binom{26}{5}=65{,}780$ or
$\binom{26}{6}=230{,}230$ candidate sets, respectively. The exhaustive
stabilizer test in Appendix~\ref{app:certificate} finds no rigid set
in either family. A rigid set containing the origin would remain rigid
after deleting it, so it cannot lower these bounds. The appendix
supplies a nested chain of rigid sets of every size from $12$ to $16$.
Complementation gives the rest of $\mathcal R_2(5)$.

For $6\le d\le11$, a size $k=d+e$ with $e=1$ violates the distinct-column
bound, and $2\le e\le4$ is impossible by duality with an empty spectrum.
For $d=6$, $e=5$ gives $k=11$, excluded by the rank-five computation.
These obstructions give the stated lower bounds. The certificate
supplies rigid sets at every cardinality from the lower bound through
$2^{d-1}$ for $5\le d\le9$, through $333$ for $d=10$, and through $399$
for $d=11$. For $d=10,11$ and $3(d^2+d+1)\le t\le2^{d-1}$,
Lemma~\ref{lem:randomsubsetbound} bounds the probability of nonrigidity
by $\exp((d^2+d+1)\log2-t/4)<1$, since $\log2<3/4$.
This covers the remaining cardinalities in the lower half;
complementation completes the spectra.
\end{proof}

\begin{lemma}\label{lem:binarycoset}
For every $d\ge12$,
\[
 [2d,\,2d+2^{d-3}]\cap\mathbb Z\subseteq\mathcal R_2(d).
\]
\end{lemma}
\begin{proof}
The sizes $2d,2d+1,2d+2$ are supplied by Lemma~\ref{lem:graphicseeds}.
Write $W=\F_2^{d-1}$, $V=W\oplus\F_2e$ and take the core $H_d\subset W$
from that lemma. Map each standard basis vector of $W$ to the nonzero
vector of $\F_2^2$ corresponding to its color in the proper three-coloring
of $F_{d-1}$. The resulting linear map $\varphi$ has nonzero values on
all basis vectors and on all edge differences, so
$W_0=\ker\varphi$ is disjoint from $H_d$ and $|W_0|\ge2^{d-3}$.
For each odd $u$ with $3\le u<2^{d-3}$, choose any $u$-subset $Z$ of $W_0$
and put $Y=H_d\cup(e+Z)$. Over $\F_2$ a dependent triple of distinct
nonzero vectors has sum zero. A triple with one or three new points
has nonzero $e$-coordinate; one with two new points would require
$z+z'\in H_d\cap W_0$, which is impossible. Every old point occurs in
a dependent triple, so $H_d$ is intrinsically recognizable in $Y$.
A linear stabilizer of $Y$ must fix $W$ pointwise by rigidity of $H_d$.
It sends $e$ to $e+v$ for $v\in W$ and must stabilize $Z$ by translation.
If $v\ne0$, its orbits all have size two, contradicting the odd size of $Z$.
Thus $Y$ is rigid. Adding the origin preserves rigidity and supplies
the next even size. Together with the graphic seeds this proves the interval.
\end{proof}

\begin{theorem}\label{thm:binaryinterval}
For all $d\ge5$ the spectrum is
$\mathcal R_2(d)=[a_2(d),2^d-a_2(d)]\cap\mathbb Z$. Its minima for
$5\le d\le16$ are the values in Theorem~C; for $d\ge17$ they satisfy
\begin{equation}\label{eq:binaryrecursion}
 a_2(d)=d+h+\mathbf1_{\{2^h-d-h<a_2(h)\}},\qquad h=\lceil\log_2d\rceil.
\end{equation}
\end{theorem}
\begin{proof}
The initial ranks through 11 are given by Proposition~\ref{prop:binaryspectra},
and the spectra of ranks 2, 3, 4 are empty by \cite{HoffmanWelch1968}.
For $d\ge12$, Lemma~\ref{lem:binarycoset} covers the interval from $2d$
through $2d+2^{d-3}$. The probability estimate used in the preceding
proposition covers $3(d^2+d+1)\le t\le2^{d-1}$. These ranges overlap,
since $2^{d-3}\ge3(d^2+d+1)$ at $d=12$ and the inequality persists
as $d$ increases (the left side doubles and the right grows by a factor
less than two). Thus every $t$ from $2d$ to $2^{d-1}$ occurs.

We induct on $d$ for the smaller sizes. In particular, $a_2(s)\le2s$
for $6\le s<d$, by the base values and the preceding construction.
Write $h=\lceil\log_2 d\rceil$. Lemma~\ref{lem:twostage} excludes
$t<d+h$. If $t=d+s<2d$, $s\ge h+1$ and $s\ge6$, then
\[
 a_2(s)\le2s<t=d+s\le2^{s-1}+s\le2^s-2s\le2^s-a_2(s).
\]
Here $d\le2^{s-1}$ and $3s\le2^{s-1}$ for $s\ge6$. By the induction
hypothesis and duality, $t\in\mathcal R_2(d)$. For $12\le d\le16$ we
have $h=4$: the candidate with $s=4$ is impossible, while the candidate
with $s=5$ occurs exactly for $12\le d\le15$ because
$\mathcal R_2(5)=[12,20]\cap\mathbb Z$. All sizes with $6\le s<d$
are already covered. This gives $a_2(d)=d+5$ for $12\le d\le15$ and
$a_2(16)=22$, with no internal gaps.

For $d\ge17$, $h\ge5$. The preceding argument covers all sizes
$d+h+1$ through $2^{d-1}$. Duality gives $d+h\in\mathcal R_2(d)$
if and only if $2^h-d-h\in\mathcal R_2(h)$. The upper endpoint of
this latter spectrum imposes no additional restriction, because
$d+h\ge a_2(h)$ (use $a_2(5)=12$ or $a_2(h)\le2h$ for $h\ge6$).
The induction hypothesis gives precisely the criterion in
\eqref{eq:binaryrecursion}. In all cases complementation covers the
upper half and excludes sizes beyond the symmetric upper endpoint.
\end{proof}

\begin{theorem}\label{thm:binaryfinite}
Let $q$ be any odd prime power. For all $m\ge9$,
$\kappa_{2,q}(m)=a_2(m)$, attained by a code with a $4$-independent
Fourier support. In particular, for $m\ge17$, writing
$r=\lceil\log_2m\rceil$,
\begin{equation}\label{eq:binaryfinite}
 \kappa_{2,q}(m)=a_2(m)=m+r+\mathbf1_{\{2^r-m-r<a_2(r)\}}.
\end{equation}
\end{theorem}
\begin{proof}
For $9\le m\le16$, the certificate supplies rigid auxiliary sets of
size $a_2(m)$ in rank $a_2(m)-m$, with row-code distance at least $5$.
Their dual column sets yield $4$-independent rigid Fourier supports.
The necessary rigidity of any exact realization gives the matching lower
bound $a_2(m)$.

For $m\ge17$ one has $r=\lceil\log_2m\rceil\ge5$, so Corollary~\ref{cor:finitebridge}
applies with $p=2$. It suffices to establish existence at dimension
$m+r+1$ whenever the smaller candidate fails, with a $4$-independent
support. For $r=5,6,7,8$, Proposition~\ref{prop:binaryspectra} determines
exactly when the smaller dimension occurs.
When it fails, take $s=r+1$, $k=m+s$. The appendix certifies rigid
$k$-sets $T\subseteq\F_2^s$ with minimum row-code distance at least $5$
for the following $(s,k)$ ranges:
\[
 (6,23\!:\!38),\quad(7,54\!:\!71),\quad(8,118\!:\!136),\quad
 (9,245\!:\!265),
\]
where $a\!:\!b$ denotes all integers from $a$ to $b$ inclusive.
These are exactly the required auxiliary dimensions and cardinalities.
Listing $T$ in $H$ and taking a generator matrix for $\ker H$ gives a
rigid $4$-independent support and hence the asserted exact realization.

For $r\ge9$, put $s=r+1\ge10$, $N=2^s$, $k=m+s$. Then
$N/4\le k\le N/2+s\le3N/4$. The first term of~\eqref{eq:finiteprob}
is bounded above by
\[
 \exp\bigl((s^2+s+1)\log2-3\cdot2^s/32\bigr)<1/2,
\]
and its second term by $5\cdot2^{5s+4-2^{s-2}}<1/2$.
Both inequalities hold at $s=10$ and remain true thereafter: the
exponents decrease strictly on increasing $s$ (for the first, use
$3\cdot2^s/32>(2s+2)\log2$). Thus the finite probability criterion
ensures a rigid auxiliary set of the required distance for every
such $m$. This proves the upper bound $m+r+1$ without an asymptotic
restriction. Together with the lower bound and the finite bridge, it
proves the formula for $\kappa_{2,q}(m)$.

Finally every exact realization has a rigid support, so
$a_2(m)\le\kappa_{2,q}(m)$. Lemma~\ref{lem:twostage} gives the lower
bound $m+r$ for $a_2(m)$; by duality, a rigid set of that size exists
if and only if $2^r-m-r\in\mathcal R_2(r)$. These facts give the same
two alternatives for $a_2(m)$, proving the equality. Theorem~\ref{thm:binaryinterval}
converts the membership criterion into \eqref{eq:binaryfinite}.
\end{proof}

\paragraph{A projection test for the remaining ranks.}
Bardet, Otmani and Saeed-Taha \cite{Bardet2019} use orthogonal
projections to represent codes with trivial hulls by weighted graphs.
For our binary translation groups the entries depend only on the
weight of a linear functional modulo the alphabet characteristic.
This gives a finite test that works across all odd extension fields.

\begin{proposition}\label{prop:projection}
Let $q$ be odd, $\ell=\operatorname{char}\F_q$, and $S\subseteq\F_2^m$.
For $z\in\F_2^m$ put $w_S(z)=|\{s\in S:s\cdot z=1\}|$.
The full permutation group of $C(S)$ is the automorphism group of the
complete edge-colored graph on $\F_2^m$ whose color at $(x,y)$ is
$w_S(x+y)\bmod\ell$ (loops may be included). In particular, if the
color refinement initialized by $\{0\}$ and its complement ends in
singleton classes, then $\Aut(C(S))=A$.
\end{proposition}
\begin{proof}
By Proposition~\ref{prop:hull}, $C(S)$ is LCD. Its orthogonal projection
along $C(S)^\perp$ is the matrix
\[
 P_{xy}=2^{-m}\sum_{s\in S}(-1)^{s\cdot(x+y)}
       =2^{-m}\bigl(|S|-2w_S(x+y)\bigr)\in\F_q.
\]
Indeed the character rows have Gram matrix $2^m I$. A coordinate
permutation preserves the code if and only if it preserves $P$ under
simultaneous row and column permutation: preservation of the code also
preserves its orthogonal complement, and the image of $P$ is the code.
As $2$ is invertible, equality of entries is exactly equality of the
corresponding integer weights modulo $\ell$.

Start with the two classes $\{0\}$ and $A\setminus\{0\}$. At each step
split a class according to the counts of incident colors into every
current class. Each such split is invariant under any graph automorphism
fixing $0$. If all classes become singletons, the stabilizer of $0$
is trivial. Since all translations preserve $P$, the full group is $A$.
\end{proof}

\begin{corollary}\label{cor:binaryall}
For every odd prime power $q$ and every $m\ge2$,
$\kappa_{2,q}(m)=a_2(m)$. In particular, the values for $m=2,3,4$
are $+\infty$, and those for $m=5,6,7,8$ are $12,12,12,13$, respectively.
\end{corollary}
\begin{proof}
Proposition~\ref{prop:universalbound} rules out exact realizations if the
rigidity spectrum is empty. Theorem~\ref{thm:binaryfinite} handles $m\ge9$.
For $5\le m\le8$ take the following supports (integers denote binary vectors):
\begin{center}\small
\begin{tabular}{c l}
\toprule
$m$ & $S$\\ \midrule
5 & $8,26,21,5,19,4,17,7,11,14,22,18$\\
6 & $6,54,2,9,21,48,37,12,40,16,29,26$\\
7 & $21,124,80,88,86,36,101,66,4,11,100,68$\\
8 & $117,60,124,153,76,85,61,70,234,94,12,189,207$\\
\bottomrule
\end{tabular}
\end{center}
For each $\ell\in\{3,5,7,11,13\}$, the deterministic refinement in
Appendix~\ref{app:certificate} gives a singleton partition after three
rounds for each of these sets. For $\ell>13$, the weights range from zero
through $|S|\le13$, so color equality is integer equality; an automorphism
then preserves the colors modulo 3 as well. Thus Proposition~\ref{prop:projection}
proves exact realization over every odd alphabet. The necessary support
rigidity gives the matching lower bound from Proposition~\ref{prop:binaryspectra}.
\end{proof}

For illustration, the first four blocks beyond rank 16 give
\[
 \kappa_{2,q}(m)-m=\begin{cases}
 6,&17\le m\le46,\\
 7,&47\le m\le109,\\
 8,&110\le m\le235,\\
 9,&236\le m\le256.
 \end{cases}
\]

\begin{example}\label{ex:rigidspectrum46}
For an explicit low-dimensional certificate of the boundary $m=46$,
identify integers $0,\dots,63$ with binary vectors in $\F_2^6$ and take
\[
 Z=\{5,9,14,15,22,23,26,33,54,56,61,63\}.
\]
The exact stabilizer test in Appendix~\ref{app:certificate} shows that
$Z$ is rigid. The complement $T$ has $52$ columns and its row code
has minimum distance $22$. Let $H$ have columns $T$ and let $B$ be a
$46\times52$ generator matrix of the binary code $\ker H$.
By Lemma~\ref{lem:dualcolumns}, the columns of $B$ form a rigid set
$S\subseteq\F_2^{46}$. Since $\ker B$ is the row space of $H$, the
distance bound gives $4$-independence of $S$. Thus for every odd prime
power $q$, Theorem~\ref{thm:primeFourier} gives a $[2^{46},52]_q$
Fourier code $C(S)$ with full permutation group $C_2^{46}$.
Adjoining $0$ to $Z$ deletes the zero column of $H$, preserving its
rank and row-code distance. Repeating the construction gives a
$[2^{45},51]_q$ code with full permutation group $C_2^{45}$. Theorem~\ref{thm:binaryfinite} proves
optimality of both; the next rank $m=47$ requires the additional dimension.
\end{example}

\section{Exceptional blocks and self-similar counting}\label{sec:exception}
A dimension increment of one is atypical but arithmetically
structured. We quantify the exception set both within each
prime-power block and in aggregate.

\begin{definition}
Fix a prime $p$ and a prime power $q$ with $p\mid(q-1)$. Put
\[
 \mathcal E_{p,q}=\left\{m\in\mathbb Z:m\ge2,\ \kappa_{p,q}(m)>
 m+\lceil\log_p m\rceil\right\},\qquad
 E_{p,q}(M)=|\mathcal E_{p,q}\cap[1,M]|.
\]
The possible field dependence at finitely many small parameters will not
affect the asymptotic formulas below.
\end{definition}

\begin{theorem}
\label{thm:exceptioncount}
For each fixed prime $p$ and all sufficiently large integers $r$, put
$h_r=\lceil\log_p r\rceil$ and
$\delta_p(r)=a_p(r)-r-h_r\in\{0,1\}$.
For every prime power $q$ satisfying $p\mid(q-1)$, the following hold.
\begin{enumerate}[label=(\roman*),nosep]
\item In the complete exponent block $p^{r-1}<m\le p^r$, the exceptional
parameters form precisely the terminal interval
\begin{equation}\label{eq:excepblock}
 p^r-r-a_p(r)<m\le p^r,
\end{equation}
containing exactly
\begin{equation}\label{eq:excepblocklength}
 e_p(r)=r+a_p(r)=2r+h_r+\delta_p(r)
\end{equation}
integers.
\item There is an integer $c_{p,q}$ bounded in absolute value in terms
of $p$ alone, such that for all sufficiently large integers $R$, with
$H=\lceil\log_p R\rceil$, the exact identity holds:
\begin{equation}\label{eq:exprecursionsum}
 E_{p,q}(p^R)=R(R+1)+HR-
 \frac{p^H-1}{p-1}+E_{p,q}(R)+c_{p,q}.
\end{equation}
In particular,
\begin{equation}\label{eq:expendpoint}
 \boxed{E_{p,q}(p^R)=R(R+1)+HR-
 \frac{p^H-1}{p-1}+O_p((\log R)^2).}
\end{equation}
\item For arbitrary real $M\to\infty$,
\begin{equation}\label{eq:excepasymp}
 \boxed{E_{p,q}(M)=(\log_p M)^2+
 (\log_p M)\log_p\log_p M+O_p(\log M).}
\end{equation}
In particular,
$E_{p,q}(M)\sim (\log_p M)^2$, uniformly in the splitting alphabet.
\end{enumerate}
\end{theorem}
\begin{proof}
The precise threshold of Theorem~\ref{thm:finalthreshold} states that,
for all large $m$ with $r=\lceil\log_p m\rceil$,
\[
 m\in\mathcal E_{p,q}\quad\Longleftrightarrow\quad
 m>p^r-r-a_p(r).
\]
For large $r$, the right-hand threshold lies strictly between
$p^{r-1}$ and $p^r$, since
$a_p(r)=r+O_p(\log r)$.  Thus the full block has exactly
$r+a_p(r)$ exceptional integers, proving (i).

For all $r\ge1$ let $e_{p,q}(r)$ be the actual number of exceptional
integers in the block $p^{r-1}<m\le p^r$; define
$I_{p,q}(r)=\mathbf1_{\{r\in\mathcal E_{p,q}\}}$ (in particular,
$I_{p,q}(1)=0$). By Theorem~\ref{thm:finalthreshold}, for all large $r$,
$\delta_p(r)=I_{p,q}(r)$. Thus (i) gives
\[
 e_{p,q}(r)=2r+\lceil\log_p r\rceil+I_{p,q}(r)
\]
for every $r$ beyond a common threshold depending only on $p$.
Consequently the integer
\[
 c_{p,q}=\sum_{r\ge1}\bigl(e_{p,q}(r)-2r-\lceil\log_p r\rceil-I_{p,q}(r)\bigr)
\]
is a finite sum and is bounded in absolute value uniformly in the
splitting alphabet. For all $R$ beyond that threshold, summing this
identity gives
\[
 E_{p,q}(p^R)=\sum_{r=1}^R\bigl(2r+\lceil\log_p r\rceil\bigr)
 +E_{p,q}(R)+c_{p,q}.
\]
Writing $H=\lceil\log_p R\rceil$, the elementary sum
$\sum_{r=1}^R\lceil\log_p r\rceil=HR-(p^H-1)/(p-1)$ proves
\eqref{eq:exprecursionsum}. By (i), every sufficiently large complete
exponent block contributes $O_p(r)$ exceptional integers. Summing this
bound over the blocks up to $R$ gives $E_{p,q}(R)=O_p((\log R)^2)$,
uniformly in $q$. This proves~\eqref{eq:expendpoint}; since
$p^H=O_p(R)$ and $H=\log_p R+O(1)$, it also gives
$E_{p,q}(p^R)=R^2+R\log_p R+O_p(R)$.

For general $M$, choose $R$ with $p^{R-1}<M\le p^R$.
The last, potentially incomplete, exponent block contributes at most
$e_p(R)=O_p(R)$ exceptional integers.  Therefore
\[
 E_{p,q}(M)=E_{p,q}(p^{R-1})+O_p(R)
 =R^2+R\log_p R+O_p(R).
\]
Since $R=\log_p M+O(1)$, this is precisely~\eqref{eq:excepasymp}.
\end{proof}

\begin{corollary}
\label{cor:selfsimilar}
Fix a prime $p$.  For all sufficiently large $h$, precisely
\[
 \boxed{h+a_p(h)=2h+\lceil\log_p h\rceil+\delta_p(h)}
\]
integers $r$ in the range $p^{h-1}<r\le p^h$ satisfy
$a_p(r)=r+\lceil\log_p r\rceil+1$.  These integers are consecutive
and end at $p^h$.
Consequently, for large $R$ the number of such $r\le R$ is
\[
 (\log_p R)^2+(\log_p R)\log_p\log_p R+O_p(\log R).
\]
\end{corollary}
\begin{proof}
For all sufficiently large ranks $r$, the equality
$a_p(r)=\kappa_{p,q}(r)$ in Theorem~\ref{thm:finalthreshold} identifies
the condition in the statement with $r\in\mathcal E_{p,q}$. Apply
Theorem~\ref{thm:exceptioncount}(i) and (iii) with the ambient parameter
$r$ in place of $m$. The finite starting values affect the count by
at most a bounded amount.
\end{proof}

\begin{corollary}\label{cor:binarycount}
For every odd prime power $q$, the exception set is independent of $q$.
In a block $2^{r-1}<m\le2^r$, its size $e_2(r)$ is
\[
 e_2(r)=\begin{cases}2^{r-1},&1\le r\le5,\\
 r+a_2(r),&r\ge6.\end{cases}
\]
The exceptions are always a terminal interval. For every integer $R\ge16$
with $H=\lceil\log_2 R\rceil$,
\begin{equation}\label{eq:binarycount}
 E_{2,q}(2^R)=R(R+1)+HR-2^H+1+E_{2,q}(R)-6.
\end{equation}
\end{corollary}
\begin{proof}
Corollary~\ref{cor:binaryall} and Theorem~\ref{thm:binaryinterval}
show directly that all ranks $2\le m\le32$ are exceptional. For $r\ge6$,
\eqref{eq:binaryfinite} gives the threshold $2^r-r-a_2(r)$,
which lies in the block since $r+a_2(r)\le3r\le2^{r-1}$.
For every $r\ge17$, \eqref{eq:binaryrecursion} and the equality
$\kappa_{2,q}(r)=a_2(r)$ give
\[
 e_2(r)=2r+\lceil\log_2r\rceil+\mathbf1_{\{r\in\mathcal E_{2,q}\}}.
\]
To include all initial ranks, subtract the right side from $e_2(r)$.
The only nonzero differences through rank 16 are
\[
 \begin{array}{c|rrrrrrrrr}
 r&1&2&3&4&5&6&7&8&16\\ \hline
 \text{difference}&-1&-4&-5&-3&2&2&1&1&1
 \end{array}
\]
by the stated block sizes and initial rigidity numbers. Their sum is
$-6$. Summing for $1\le r\le R$ and using the ceiling-logarithm sum
from Theorem~\ref{thm:exceptioncount} gives \eqref{eq:binarycount}.
\end{proof}

\paragraph{Further questions.}
For odd primes it remains to determine whether every nonempty rigidity
spectrum is an interval and to compute the finite initial spectra needed
for a fully effective recursion. Characterizing all Fourier supports
with affine full permutation group beyond short independence is also
open. Exact regular realization in the modular case requires different
methods, since the regular module is no longer semisimple.

\appendix
\section{Reproducible binary certificates}\label{app:certificate}
The supplementary source file \texttt{Fourier\_Rigidity\_Certificate\_v11.cpp}
contains all witness lists and a deterministic C++17 verifier, using only
integer arithmetic. No random search or external libraries are needed.
Compile and run it with, for example,
\begin{verbatim}
g++ -O2 -std=c++17 Fourier_Rigidity_Certificate_v11.cpp -o cert
./cert
\end{verbatim}
Keep assertions enabled. A successful run exits with status zero and
prints \texttt{All v11 checks passed.} The verifier also checks the
initial correction $-6$ in Corollary~\ref{cor:binarycount} from the
displayed initial values and block sizes.
Integers encode binary vectors in the usual bit order; addition is XOR.
We explain the exact tests so that they can also be implemented independently.

\paragraph{Stabilizer and distance tests.}
For a set $S\subseteq\F_2^d$ use the function $w_S(u)$ of
Proposition~\ref{prop:projection}. Every linear stabilizer preserves the
signature of each vector $x\in S$,
\[
 \left(\bigl|\{u\ne0:u\cdot x=1,\ w_S(u)=j\}\bigr|\right)_{j=0}^{|S|},
\]
because the contragredient action permutes the functionals and preserves
their weights. The test selects a basis inside $S$, rejecting nonspanning
sets. It enumerates the possible images of basis vectors among elements
of the same signature, discarding linearly dependent images. At depth $j$,
for every vector in the span of the first $j$ basis vectors, it compares
membership in $S$ with membership of the image in $S$. These tests cannot
discard any actual stabilizer. At depth $d$, an independent image list
is an invertible map and the membership test on the full space is exactly
the condition to preserve $S$. The set is rigid precisely when the only
accepted map is the identity. The distance of a full-rank matrix listing
$S$ is checked as $\min_{u\ne0}w_S(u)$.

\paragraph{Finite spectrum tests.}
The rank-five nonexistence calculation lists all sets of the form
$\{1,2,4,8,16\}\cup E$, with $E$ a subset of the other 26 nonzero
vectors of size 5 or 6. Every spanning set of the corresponding size
not containing zero is linearly equivalent to one on this list.
The numbers tested are $65{,}780$ and $230{,}230$; neither list contains
a rigid set. The existence checks use the stored ordered witness lists:
each indicated prefix is tested for rigidity. The following are the
inclusive ranges checked directly, with all tests successful.
\begin{center}
\begin{tabular}{c|rrrrrrr}
rank $d$ &5&6&7&8&9&10&11\\\hline
first size&12&12&12&13&14&15&16\\
last size&16&32&64&128&256&333&399
\end{tabular}
\end{center}
Complementation and the explicit probability estimate in the proof of
Proposition~\ref{prop:binaryspectra} supply the remaining sizes.

\paragraph{Auxiliary distance tests.}
For the upper-bound constructions in Theorem~\ref{thm:binaryfinite},
the verifier checks both rigidity and every nonzero functional on each
required witness set. For $9\le m\le16$, the individual minimum distances,
in increasing order of $m$, are $5,5,5,6,7,7,7,7$.
The following table gives the minima over the four larger families.
\begin{center}
\begin{tabular}{c|c|r}
auxiliary rank & cardinalities & minimum distance over family\\\hline
6&23--38&8\\
7&54--71&19\\
8&118--136&48\\
9&245--265&102
\end{tabular}
\end{center}
The boundary example in Section~\ref{sec:examples} is also checked
separately, with both auxiliary distances equal to 22.

\paragraph{Projection-color test.}
For the four supports in Corollary~\ref{cor:binaryall}, the following
pseudocode describes the test in each characteristic $\ell$.
All counts and labels in this procedure are integers.
\begin{enumerate}[nosep,leftmargin=2em]
\item Precompute $w(z)=w_S(z)\bmod\ell$ for every $z\in\F_2^m$.
Initialize the class labels by $c(0)=1$, $c(x)=0$ for $x\ne0$.
\item For every $x$, form the signature consisting of $c(x)$ followed by
all counts $|\{y:c(y)=j,\ w(x+y)=b\}|$ for current labels $j$ and
colors $0\le b<\ell$.
\item Assign new consecutive class labels to the distinct signatures,
using any consistent ordering. Repeat until no further split occurs or
all $2^m$ classes are singletons.
\end{enumerate}
The verification checks all $20$ pairs
$(m,\ell)\in\{5,6,7,8\}\times\{3,5,7,11,13\}$.
In every case the partition is discrete after three rounds. This is a
sufficient certificate of trivial stabilizer, not a heuristic assertion
that an inconclusive refinement would imply nontrivial stabilizer.

\Needspace{14\baselineskip}
\section*{Funding}
This work was supported by the National Natural Science Foundation of China (grant number 12571003).

\section*{AI Use Declaration}
During the preparation and revision of this manuscript, generative AI tools were used for literature searches, comparisons with related work, mathematical reasoning and proof checking, finding examples, and drafting and editing the manuscript. The mathematical claims, proofs, and final presentation remain the responsibility of the authors.

\section*{Data Availability}
The deterministic computational certificate and all witness lists are supplied in the accompanying C++17 source file; Appendix~\ref{app:certificate} describes the algorithms and verification ranges. No external datasets were used.

\section*{Competing Interests}
The authors declare no competing interests.

\end{document}